\documentclass[11pt,reqno]{amsart}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,decorations.markings}
\usepackage{kiwi}
\RequirePackage[unicode,bookmarksnumbered,pdfdisplaydoctitle,
  colorlinks,allcolors=kiwilink]{hyperref}
\newcommand{\kiwititle}[2]{\title[#1]{#2}\hypersetup{pdftitle={#2}}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\declaration}[1]{\par\addvspace{\smallskipamount}%
  \noindent\textit{#1.}\enspace\ignorespaces}
\newcommand{\provenance}{\declaration{Provenance and use of AI}}
\newcommand{\funding}{\Needspace{3\baselineskip}\declaration{Funding and competing interests}}
\newcommand{\doiref}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\kiwirunningheads

\colorlet{sea}{kiwilink}
\colorlet{ochre}{kiwiaccent}
\newcommand{\D}{\mathbb D}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\R}{\mathbb R}
\DeclareMathOperator{\crad}{crad}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\dist}{dist}
\newcommand{\arm}{\longleftrightarrow}

\kiwititle{Sharp one-arm probabilities}{Sharp one-arm probabilities for critical site percolation on the triangular lattice}
\kiwiauthor
\date{January 2, 2027}

\begin{document}
\begin{abstract}
For critical site percolation on the triangular lattice, we show that
the probability of a white arm from the origin to the inner boundary of
a finite simply connected domain is
$c_*R^{-5/48}(1+O(R^{-\eta}))$. Here $R$ is the conformal radius at the
origin, the lattice has unit spacing, and $c_*,\eta>0$ are independent
of the domain. The estimate gives an absolute normalization for the
Euclidean radius of the origin cluster. A separate approximation by
directional widths yields a positive leading constant for its diameter.
Two crossing martingales give the drift and variance of a radial
exploration. We then couple the site colors near the origin in
two domains, conditioning in each on an arm from the boundary. This gives the
cost of an arm from one site by comparison across scales.
\end{abstract}
\maketitle

\section{Introduction}

Given that the cluster of the origin reaches distance $r$, how likely
is it to reach $2r$? At criticality on the triangular lattice the
answer tends to $2^{-5/48}$. Multiplying the probability of reaching
$r$ by $\log r$ would leave that limit unchanged. Are the errors in
the ratios summable over successive doublings?

The one-arm exponent $5/48$ is due to Lawler, Schramm and Werner
\cite{LSW}. It is part of the picture of conformal invariance and
critical exponents developed in \cite{Smirnov,SW,CN}.
Garban, Pete and Schramm \cite[Section 5.1]{GPS} give the ratio
limit for every fixed dilation. We prove a power bound on the
relative error in the asymptotic $c_*r^{-5/48}$, with $c_*>0$.
Using conformal radius gives a uniform estimate over domain shapes.

\subsection{The event and its normalization}
Sites of the triangular lattice have nearest-neighbor distance one.
Each site is independently white or black with probability $1/2$ each,
and we identify a site with its closed hexagonal Voronoi tile. A \emph{domain}
$U$ is the interior of a finite edge-connected union of tiles without
holes. We require that $U$ contain the site $0$. Its boundary is a
Jordan curve since three tiles meet at each vertex. Write
$R=\crad_0 U=|\psi'(0)|$ for any conformal map
$\psi:\D\to U$ with $\psi(0)=0$.

The \emph{inner boundary} consists of the sites of $U$ sharing a tile edge
with a site outside $U$. Write $\pi_U$ for the probability of a
nearest-neighbor white path in $U$ from zero to that boundary.
Both endpoints must be white. We do not condition on the color of zero. We write $a=5/48$ throughout.

\begin{theorem}[Uniform one-arm law]\label{th:arm}
There are absolute constants $c_*>0$ and $\eta>0$ such that
\begin{equation}\label{eq:arm}
               \pi_U=c_*R^{-a}\bigl(1+O(R^{-\eta})\bigr)
                  \qquad(R\to\infty)
\end{equation}
uniformly over the domains above. The implicit constant is independent
of the diameter and boundary geometry of $U$.
\end{theorem}

Let $K$ be the set of sites of the white cluster of zero in the full
plane, with $K=\{0\}$ if zero is black. Write $d_{\rm g}$ for graph
distance on the full lattice. Let $c_H$ denote the conformal radius at
the center of a regular hexagon of circumradius one.

\begin{corollary}[Euclidean and graph radii]\label{cor:radius}
With $\eta$ replaced by $\min(\eta,1)$ in Theorem~\ref{th:arm}, as
$r\to\infty$ we have
\begin{align}
 \PP(0\arm\{z:|z|\ge r\})
  &=c_*r^{-a}\bigl(1+O(r^{-\eta})\bigr), \label{eq:disk}\\
 \PP\bigl(\max_{z\in K}d_{\rm g}(0,z)>r\bigr)
  &=c_*c_H^{-a}r^{-a}\bigl(1+O(r^{-\eta})\bigr).\label{eq:graph}
\end{align}
The connection in \eqref{eq:disk} is white and includes the origin.
\end{corollary}

\begin{proof}[Deduction from Theorem~\ref{th:arm}]
The tiles centered at distance at most $s$ form a domain. A nonzero
center can step inward, and each excluded center can step outward
indefinitely. The domain lies between concentric disks of radii
$s\pm O(1)$ and hence has conformal radius $s+O(1)$. A path out to
distance at least $r$ must meet the inner boundary for $s=r-2$.
Conversely a boundary site for $s=r+2$ has a neighbor farther than
$r+2$, so the boundary arm reaches past $r$. These two estimates give
\eqref{eq:disk}, decreasing $\eta$ to at most one if necessary.
The graph ball of integer radius $j$ has as its inner boundary exactly
layer $j$. Its tiles lie between regular hexagons of circumradii
$j\pm O(1)$, by the six step directions. Its conformal radius is thus
$c_Hj+O(1)$. Taking $j=\lfloor r\rfloor+1$ proves \eqref{eq:graph}.
\end{proof}

The Euclidean diameter $D_K=\max_{z,z'\in K}|z-z'|$ lies between the
Euclidean radius and twice that radius. This comparison alone leaves
an uncertainty of a factor $2^a$ in its tail constant.

\begin{theorem}[Diameter]\label{th:diam}
There is a constant $c_{\rm diam}>0$ such that, as $r\to\infty$,
\[
 \PP(D_K>r)=c_{\rm diam}r^{-a}
 \left(1+O\left(\left(\frac{\log\log r}{\log r}\right)^2\right)\right).
\]
For the cluster of the origin's own color the constant is $2c_{\rm diam}$.
\end{theorem}

Section~\ref{sec:diam} expresses $c_{\rm diam}/c_*$ as a limit of
finite linear combinations of powers of polygonal conformal radii.
Neither constant is evaluated numerically. The result concerns this
lattice and this choice of mesh.

\subsection{The planar one-arm problem}
Schramm \cite[Problem 3.1]{Sch} asked for sharper estimates, in
particular up to multiplicative constants, for two probabilities.
His first example concerns the \emph{diameter} of the cluster of the
origin. Theorem~\ref{th:diam} gives a leading constant for precisely
that event. The second example concerns pivotal sites. For the
corresponding alternating four-arm probability, Du, Gao, Li and Zhuang
\cite[Theorem 1.3]{DGLZ} obtained $C n^{-5/4}(1+o(1))$.

Mendelson, Nachmias and Watson~\cite[Theorem 1.2]{MNW} used a rate in Cardy's formula to sharpen the half-plane one-arm estimate to $R^{-1/3}\exp(O(\sqrt{\log\log R}))$. They noted that their method did not reach the full plane.
The work of Du, Gao, Li and Zhuang gives power errors for half-plane arms and for particular
variants of planar polychromatic arms. They explain in
\cite[Remark 1.6(1)]{DGLZ} why their argument left the planar one-arm problem open.

The uniform one-arm law and the diameter estimate appeared in the
notes merged into my repository on 14 December 2026 (commit
\texttt{3118f7bb}). Two later manuscripts concern the same lattice.
Damböck~\cite{Dambock}, dated 26 December, compares lattices tile by
tile and states a power-error asymptotic for monochromatic $j$-arm
probabilities in round annuli for each fixed $j\ge1$. The argument
also allows a single arm to start at a single site, giving the
form of the disk estimate~\eqref{eq:disk}. Shen~\cite{Shen}, dated 1 January 2027,
uses a discrete radial exploration to obtain two-sided bounds of order
$(r/R)^{5/48}$ for an arm between radii $r$ and $R$. Here Theorem~\ref{th:arm} is uniform over simply
connected tile domains, and Theorem~\ref{th:diam} concerns the
cluster diameter.

A single chordal exploration does not describe the event. The analogous
approach in the disk calls for a quantitative approximation of a
radial exploration or of the whole loop ensemble. For rates of
convergence of discrete curves see Binder and Richards \cite{BR}.
For our purposes it suffices to estimate two conditional moments
of the moving tip and the transform of the final conformal radius.
The quantitative passage from the lattice to the continuum comes
from Proposition~\ref{pr:cardy}, a power bound for the error in
Cardy's crossing formula. It uses the conformal radius at the origin
and the separation of the marks in disk coordinates. Our estimate
requires no upper bound on the domain diameter, even after deletions.
Such a bound enters the threshold in \cite[Theorem 6.10]{BR}.

There is an important distinction between an annulus and a site.
For an annulus of fixed positive inner radius, Sun, Xu and Zhuang
\cite[Theorem 1.1]{SXZ} proved Cardy's predictions for the limiting
probabilities of an open crossing \cite{CardyON} and of simultaneous
open and closed crossings \cite{CardyAnn}. One can then let the inner
radius tend to zero in the first formula. An arm starting at a single
lattice site asks for the two limits together, with the inner radius
of order the mesh. The constant $c_*$ records this microscopic
choice. For a fixed domain Camia \cite[Theorem 2.1]{Cam} obtained
the conformal radius dependence after division by a lattice one-arm
probability. Theorem~\ref{th:arm} supplies the absolute normalization
and controls the error even when the domain varies with the mesh.

Consider, for instance, the weight of a site in the cluster
measure of \cite[Theorem 5.1]{GPS}. At mesh $s$ it is $s^2$ divided
by the one-arm probability to the boundary of $(-1,1)^2$.
Write $\rho$ for the conformal radius of this square at zero. With our convention of an
arm from a single unconditioned site, the weight is asymptotic to
$c_*^{-1}\rho^a s^{2-a}$. Indeed the square in lattice units has
conformal radius $\rho/s$, up to a bounded error from the boundary
tiles. The factor $\rho^a$ disappears for the unit disk, while a
change in the convention at the starting site can change the
microscopic constant. A related normalization appears in
the companion paper \cite{Profile}, where the spatial mass
scale is $r^2$ times the probability in \eqref{eq:disk}. A slowly
varying factor would persist in both applications.

\subsection{Outline of the proof}
Lawler, Schramm and Werner \cite[Theorem 1.2]{LSW} studied how
closely the union of clusters meeting the unit circle approaches
zero in the scaling limit. We start on the lattice with the exterior
of $U$ colored white and explore the white clusters attached to it.
As the exploration proceeds, a black arc forms on the boundary of
the remaining component. When the arc closes up, the origin is
shielded. How much conformal radius has been lost by then?

In the disk chart, write $x$ for the angular length of the black arc
and use loss of log conformal radius as time. The continuum picture
suggests a diffusion with generator
\[
             3\,\frac{d^2}{dx^2}+\cot(x/2)\frac{d}{dx},
\]
reflected at zero and killed at $2\pi$. The transform of the killing
time has its first pole at $-5/48$ \cite{LSW,SSW}. To recover this
pole's contribution on the lattice, we group the steps of
Section~\ref{sec:peel} into short blocks. Following the method of
Lawler, Schramm and Werner \cite[Proposition 3.4]{LERW}, we expand
two martingales to separate the first two moments of the motion
(Section~\ref{sec:blocks}). Here they come from Cardy's formula.
The domains at the ends of the blocks are random, which is why
Appendix~\ref{sec:cardy} proves a crossing estimate uniform in
the domain. Section~\ref{sec:transform} uses those moments directly
in the equation for the transform.

Inverting the transform lets us detect a remaining radius of order
$\ell$, where $1\ll\ell\ll R$. We still have to bridge the distance
from $\ell$ to a single tile. In Section~\ref{sec:couple} we use
the same $\ell$ in two domains of comparable conformal radii. Once
the explorations reach this scale, a circuit coupling makes their
interiors agree with high probability. The unknown factor for
passing from $\ell$ to one site therefore cancels in the ratio.
The error is summable over doublings, giving Theorem~\ref{th:arm}.
Finally, testing that theorem on polygons recovers the joint law of
directional extents needed to estimate the diameter.

\subsection{Conventions}
The initial conformal radius is $R$, the current one is $m$, and
$t=\log(R/m)$. We write $A\lesssim B$ if $A\le CB$ for a uniform
constant, and $A\asymp B$ if both comparisons hold. Constants may
change from line to line. All logarithms are natural. For references
with an arXiv identifier we use the preprint numbering.
The separate Lean proof of these results is described at the end of
the paper, together with the scope of its crossing estimate.

\section{A radial exploration on the lattice}\label{sec:peel}
\subsection{The component left at the end}
For the exploration we color every exterior tile white and
wire them together. Let $Q$ consist of these tiles and all white tiles
connected to them. Thus $\pi_U=\PP(0\in Q)$. Delete $Q$ and its
neighbors, and let $U_*$ be the component at zero, with the convention
$U_*=\varnothing$ if zero was deleted. Our random variable is
\[
 T=\log\frac{R}{\crad_0 U_*},\qquad T=+\infty\ \text{if }U_*=\varnothing.
\]
The event $T=+\infty$ includes the possibility that a black origin is
next to $Q$. This is one reason to work with the distribution of $T$
at intermediate radii instead of identifying its atom at infinity with
the desired arm probability.

At each step we retain a domain $D$ containing zero. Its boundary
edges inherit the colors of the adjoining tiles outside $D$. Starting
at a distinguished vertex (the \emph{tip}) we see, counterclockwise, a white
arc followed by a black arc. Either arc may be empty. Initially we
choose any tip on the all-white boundary. We stop if the boundary is
all black.

For a nonterminal step we inspect the tile $P$ inside the first white
edge after the tip. We remove $P$ and keep only the component $V$ of
zero. If zero was removed the algorithm stops. Otherwise there is a
single new boundary arc along $P$, as the following lemma shows. The
new tip is its first endpoint if $P$ is white and its last endpoint if
$P$ is black, in counterclockwise order.

\begin{lemma}[Exploration rule]\label{lem:peel}
The retained domain again has the indicated two-arc boundary and,
conditionally on the exploration so far, its colors are independent and
fair. The terminal domain is $U_*$.
\end{lemma}
\begin{proof}
Read the six edges of $P$ in cyclic order, marking an edge if the
tile across it belongs to $D$. There is at least one unmarked edge,
the one through which $P$ was chosen. The neighbors along a maximal
run of marks stay connected after $P$ is removed, since consecutive
ones share an edge. Conversely, take two different runs. In each
of the two gaps between them choose an unmarked edge. A simple arc
joining their midpoints through the interior of $P$ is a crosscut
of the Jordan domain $D$. The two runs lie on opposite sides, so
no path in the remaining tiles joins them. Every component contains
a neighbor of $P$, by connectedness before the deletion. This proves
the correspondence between runs and components.

If zero survives, only its run is retained. The other components
touch $P$, which itself touches the old exterior, so the retained
domain has no holes. Its new boundary along $P$ consists of the
consecutive edges of that run. The rest of the boundary follows the
old boundary from the end of the run back to its beginning. In
particular, the disappearing boundary interval, with endpoints $a_0,b_0$ in counterclockwise order, contains the
first white edge and hence the old tip.

The replacement arc has the color of $P$. The rule for its endpoints
preserves the color order even when the entire black arc disappears.
All choices use only colors already revealed, and none of the discarded
components has to be tested. Consequently the retained colors have
their original product distribution.

The white edge used at each step faces a tile already connected to the
exterior. Every inspected tile thus belongs to $Q$ or touches $Q$. A
path from zero avoiding this deleted set remains in the retained
component at every step. Conversely, across an all-black boundary no
white path can enter from the exterior and no interior tile can adjoin
$Q$. This proves the claimed identity, including the case of deletion
of zero.
\end{proof}

\subsection{Conformal coordinates and crossings}
Let $p_D:D\to\D$ fix zero with positive derivative. We denote the
angle of the tip by $W$ and the angular length of the black arc by
$x\in[0,2\pi]$. Its starting angle is $q=W-x$ modulo $2\pi$.
Angles are measured counterclockwise. An all-white boundary has $x=0$.
Figure~\ref{fig:tip} illustrates the choice of tip.
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\footnotesize,scale=1.04]
\foreach \x/\titletext/\aa/\bb/\qq/\ww in
 {0/{Before inspection}/38/98/-42/67,
  4.7/{White tile}/34/102/-43/34,
  9.4/{Black tile}/34/102/-43/102}{
 \begin{scope}[xshift=\x cm]
 \draw[sea,very thick,densely dashed] (\ww:1.28) arc (\ww:\qq+360:1.28);
 \draw[black,very thick] (\qq:1.28) arc (\qq:\ww:1.28);
 \draw[ochre,line width=1.4pt] (\aa:1.43) arc (\aa:\bb:1.43);
 \draw[thin,gray] (\qq:1.28)--(0,0)--(\ww:1.28);
 \draw[-{Latex[length=1.5mm]},black!70] (\qq:.58) arc (\qq:\ww:.58);
 \node at ({(\ww+\qq)/2}:.83) {\ifnum\ww=67 $x$\else $x'$\fi};
 \fill (\qq:1.28) circle (1.45pt) node[below right] {\ifnum\ww=67 $q$\else $q'$\fi};
 \fill (\ww:1.28) circle (1.8pt);
 \ifnum\ww=67
   \node at (\ww:1.74) {$W$};
   \node at (\aa:1.73) {$a_0$};
   \node at (\bb:1.73) {$b_0$};
 \else
   \node[anchor=west] at (\aa:1.56) {\ifnum\ww=34 $a'_0=W'$\else $a'_0$\fi};
   \node[anchor=east] at (\bb:1.60) {\ifnum\ww=102 $W'=b'_0$\else $b'_0$\fi};
 \fi
 \node at (0,-1.92) {\titletext};
 \end{scope}
}
\end{tikzpicture}
\caption{A single step in disk coordinates, with the changing interval
marked outside each circle. The dashed arc faces white and the solid
arc faces black. Starting from the left panel, the exposed tile
determines which endpoint becomes the new tip. The angles are schematic.}
\label{fig:tip}
\end{figure}

After many deletions the diameter can still be large even when the
conformal radius $m=\crad_0 D$ has shrunk considerably. We need a
crossing estimate in terms of $m$ alone. For four counterclockwise
marks let $\Phi$ be Cardy's function for a white crossing from the first
arc to the third. We use its Schwarz--Christoffel expression in
Section~\ref{sec:blocks}. At a vertex of the boundary, a path attaches
to the arc through a boundary edge in that arc. A mark at the midpoint of an edge
splits that edge between the two adjacent arcs. The incident tile
can attach along either half-edge \cite[Lemma 2]{KS}.

\begin{proposition}[Local form of Cardy's estimate]\label{pr:cardy}
There is an absolute $\beta>0$ with the following property.
Suppose $m\ge1$ and the disk images of four boundary
vertices or mid-edges $z_1,\ldots,z_4$ have pairwise distances at least
$\delta_0>0$. With independent fair colors in $D$,
\begin{equation}\label{eq:cardy}
 \left|\PP_D([z_1,z_2]\arm[z_3,z_4])
 -\Phi(\arg p_D(z_1),\ldots,\arg p_D(z_4))\right|
 \le C(\delta_0)m^{-\beta}.
\end{equation}
\end{proposition}

Two estimates from the proof will also be used separately.
Lemma~\ref{lem:tile} puts each tile in a set of disk diameter at most
$Cm^{-1/4}$. In particular, we can place boundary marks to that
accuracy. By Lemma~\ref{lem:ann}, for $\zeta\in\partial\D$ and
$m^{-1/10}\le\rho_1\le\rho_2\le1/100$, the probability of a
monochromatic path in $D$ reaching from $|p_D-\zeta|\le\rho_1$ to
$|p_D-\zeta|\ge\rho_2$ is at most $C(\rho_1/\rho_2)^\xi$ for an
absolute $\xi>0$. Appendix~\ref{sec:cardy} proves all three estimates.

We use the Russo--Seymour--Welsh (RSW) bounds and Harris's positive
association inequality for independent sites \cite{Nolin}. In
particular, crossings of rectangles of bounded aspect ratio and
circuits in annuli of fixed ratio have probabilities bounded below
for either color. Disjoint annuli at geometrically spaced radii
therefore give a bound $C(r/s)^\alpha$, for some $\alpha>0$, on
the probability of a monochromatic arm between radii $1\le r\le s$
in the plane. Each circuit of the other color blocks the arm.

\subsection{One step near a vanishing black arc}
Use primes for the quantities in $V$, so that $a_0',b_0'$ and
$a_0,b_0$ are the respective angles of the same two physical endpoints.
Write $\delta=\log(\crad_0D/\crad_0V)$ and
$\omega_R=R^{-1/8}$, where $R$ continues to denote the initial radius.

\begin{lemma}[Tip comparison]\label{lem:step}
Whenever $m\ge R^{1/2}/2$ and $R$ is large, zero survives the step.
The removed and replacement arcs have angular lengths at most $C\omega_R$,
$0\le\delta\le C\omega_R$, and the tip has a lift with $|W'-W|\le C\omega_R$.
If $0\le x\le x_0$ for an absolute $x_0>0$ then
\begin{equation}\label{eq:reflect}
                  |x'-x|\le C\omega_R,\qquad x'-x\ge W'-W .
\end{equation}
\end{lemma}
\begin{proof}
Koebe's quarter theorem places $P$ at distance at least $m/4-O(1)$
from zero. Run a single Brownian motion from zero and record its first exits
from $V$ and $D$. Unless it hits $P$ before or at its exit from
$D$, the exit points coincide on the unchanged boundary. The
Beurling estimate, applied to the connected exterior reaching $P$,
bounds the probability of such a hit by $O(m^{-1/2})$. This bounds
both the harmonic measure of each changing arc in its own domain
and the difference of the two harmonic measures of any common
subarc. In the disk charts these measures are angular lengths
divided by $2\pi$.
The difference of the two Green functions at zero after canceling their
logarithmic singularities gives
\[
 \delta=\E_0[-\log |p_D(B_{\tau_V})|],
\]
where $\tau_V$ is the Brownian exit time from $V$. The integrand
vanishes on the common boundary. On $P$ it is $O(m^{-1/4})$ by
Lemma~\ref{lem:tile}, since the tile touches the boundary.

To keep the sign of a displacement, consider
$F=p_D\circ p_V^{-1}$. The logarithm of $z/F(z)$ is analytic,
takes the value $\delta$ at zero and has nonnegative real part by
Schwarz's lemma. Its Herglotz representation is
\begin{equation}\label{eq:herg}
\log(z/F(z))=\int \frac{e^{it}+z}{e^{it}-z}\,d\lambda(t),
       \qquad \lambda\ge0,\qquad \lambda(\partial\mathbb D)=\delta.
\end{equation}
The logarithm extends continuously to the circle, and its real part
vanishes off the replacement arc. Thus $\lambda$ is supported on that
arc. At a retained point of old angle $v$ and new angle $v'$,
\begin{equation}\label{eq:cot}
v'-v=\int\cot((v'-t)/2)\,d\lambda(t).
\end{equation}
The logarithm specifies compatible lifts. Opposite the new arc the
kernel is bounded, so the shift is $O(\omega_R)$. Comparison of angular
measures extends this estimate throughout the retained arc, including
the endpoints by continuity. Since the tips lie on the two short arcs,
their lift has the claimed bound.

Choose $a_0\le W\le b_0$. Just before the left endpoint of the
replacement the kernel in \eqref{eq:cot} is negative, so
$a_0'\le a_0$. The same sign applies to a nearby retained mark
clockwise of $a_0$. For $x$ small, either $q<a_0$ and $q'\le q$ by
this observation, or $a_0\le q\le W$ and $q'=a_0'\le a_0\le q$.
The latter case includes a reset to all white. The arc stays small, so
the lifts give $x'=W'-q'$ in both cases. Subtraction proves
\eqref{eq:reflect}.
\end{proof}

\section{Two crossing martingales and the motion of the tip}\label{sec:blocks}

The estimate for a single crossing has an error that could accumulate
over many tile deletions. We use the crossing probabilities as exact
martingales during a block of deletions, applying the approximation
only at its two ends. This is the stopping rule behind the moment
estimate of \cite[Proposition 3.4]{LERW}, here with a crossing
observable in place of the loop-erased walk observable. Two choices
of the remote marks allow us to
separate the drift from the second moment.

\subsection{Blocks and surviving marks}
Fix a sufficiently small $p>0$, and put
\[
u=R^{-p},\qquad \epsilon=u^{1/10},\qquad t_*=\tfrac12\log R.
\]
We choose $p<\min(1/24,\beta/6)$ so that $\omega_R=o(u^3)$ and
$R^{-\beta/2}=o(u^3)$. Let $t$ denote the log conformal radius lost
since the start. At each block boundary we continue if $t<t_*$ and
$2\pi-x>\epsilon$. A new \emph{block} ends as soon as its own log loss
$\Delta$ reaches $u^2$ or its signed tip displacement $w$ has
$|w|\ge u$. The global stopping conditions are tested only after the
block is complete.

\begin{lemma}[Motion of marked points]\label{lem:block}
Every block so started finishes and satisfies
\begin{equation}\label{eq:block}
0\le\Delta\le 2u^2,\qquad |w|\le2u.
\end{equation}
If a mark starts at angle $v$ at distance $d\ge Ku$ from $W$
along the shorter arc, for a sufficiently large absolute $K$, it survives and
\begin{equation}\label{eq:mark}
v_{\rm end}-v=\cot((v-W)/2)\Delta+O(u\Delta/d^2).
\end{equation}
In particular if $x\ge Ku$, then with $d=\min(x,2\pi-x)$,
\begin{equation}\label{eq:arc}
\Delta x:=x_{\rm end}-x=w+\cot(x/2)\Delta+O(u\Delta/d^2).
\end{equation}
When $x<Ku$ the whole block has black length $O(u)$ and
$\Delta x\ge w$.
\end{lemma}
\begin{proof}
Until the first threshold crossing, including the step that crosses it,
Lemma~\ref{lem:step} bounds the overshoot by $O(\omega_R)$ in either coordinate.
In particular the conformal radius stays above $R^{1/2}/2$. We first
argue up to the earlier of this crossing and termination of the
exploration.

Consider a mark initially at angular distance $d\ge Ku$. Before
its first displacement of $d/4$, its distance from the tip is at least
$3d/4-2u$, so the arc bound in Lemma~\ref{lem:step}
prevents its deletion. Its
single-step displacement is then bounded by $C\delta/d$ from \eqref{eq:cot}, including
the step that might first cross the threshold. Summing gives at most $2Cu^2/d<d/4$,
closing the induction. Replacing the kernel in \eqref{eq:cot} by its initial value
costs $O(u/d^2)$ per unit log loss. This also works on every partial segment of the
block with the tip displacement bound enlarged to $4u$ and $K$ chosen accordingly.

For $x\ge Ku$, applying \eqref{eq:mark} to $v=q$ gives \eqref{eq:arc} since
$\cot(-x/2)=-\cot(x/2)$. In this case $|\Delta x|\le Cu$ also on
partial blocks, and $\epsilon\gg u$ precludes an all-black boundary.
If $x<Ku$, use Lemma~\ref{lem:step} up to the first visit to
$[Ku,2\pi]$. Its overshoot is $O(\omega_R)$. The estimate for the remaining
segment then keeps $x=O(u)$ to the block end. Hence the one-sided
inequality \eqref{eq:reflect} applies throughout and telescopes.
Neither case allows termination, and each step removes a tile, so the
block finishes.
\end{proof}

\subsection{Conditional moments}
Expectations in the next proposition are conditional on any exploration
history at a block start.

\begin{proposition}\label{pr:mom}
The signed displacement and log loss satisfy
\begin{equation}\label{eq:mom}
|\mathbb E w|+|\mathbb E(w^2-6\Delta)|\le C u^3,\qquad
                            \mathbb E\Delta\asymp u^2.
\end{equation}
Consequently the expected total number of blocks is $O((1+t_*)u^{-2})$.
\end{proposition}
\begin{proof}
At the start of the block choose two triples of boundary vertices
$v_1,v_2,v_3$ whose angular offsets from $W$ are within $O(\omega_R)$ of
\[
(\pi/2,\pi,3\pi/2)\qquad\text{and}\qquad
          (\pi/2,\pi,4\pi/3).
\]
Lemma~\ref{lem:tile} guarantees their existence. We use the same
letters for their angles. By Lemma~\ref{lem:block} they survive and
stay separated.

For either triple consider the white crossing in the current domain
from $[\mathrm{tip},v_1]$ to $[v_2,v_3]$, with no conditions on the remaining
colors. The probability of this event is an exact martingale up to the
block end. Indeed, the next tile $P$ lies on the starting arc, and the
three remote marks are away from the interval being replaced. If $P$
is black, a crossing avoids it. Since the target arc survives in the
retained component, the whole path must then lie in that component.
Its available starting edges are exactly the surviving edges from
$b_0'$ to $v_1$. Conversely, any such crossing was already available
before deletion.

If $P$ is white, a path avoiding it is handled just as above. For a
path using $P$, cut at the last visit to $P$. The next tile belongs
to the retained component and touches the replacement arc along an
edge. This gives a crossing starting on the enlarged arc from $a_0'$
to $v_1$. Conversely a crossing starting on a new edge extends through
$P$ to the old first white edge. At either endpoint of the replacement
arc we count only attachment along an edge of the specified arc.
Merely meeting the endpoint does not supply an extra starting tile.
The second mark $q$ of the actual exploration plays no role in this identity.

Bounded optional stopping and Proposition~\ref{pr:cardy} give
\[
\mathbb E\Phi(W+w,v_1',v_2',v_3')
                     -\Phi(W,v_1,v_2,v_3)=O(R^{-\beta/2}),
\]
where primes now denote the block end. Explicitly, writing
$r_i=\cot((v_i-W)/2)$ for $1\le i\le3$, we have
\[
\Phi=G(y),\quad y=\frac{r_2-r_3}{r_1-r_3},\quad
 G'(y)=c_0[y(1-y)]^{-2/3},\quad G(0)=0,\quad G(1)=1.
\]
This is the Schwarz–Christoffel form. Direct differentiation gives
\[
\Phi_W\ne0,\qquad \frac{\Phi_{WW}}{\Phi_W}=\frac{r_1+r_2+r_3}{3},
  \qquad 3\Phi_{WW}+\sum_{i=1}^3r_i\Phi_{v_i}=0.
\]
Indeed $y_W/y=(r_2-r_1)/2$ and $(1-y)_W/(1-y)=(r_2-r_3)/2$. For the last identity, $\partial_{v_i}r_i=-(1+r_i^2)/2$ gives
$\sum_i r_i\partial_{v_i}\log y=(r_1-r_2)(r_1+r_2+r_3)/2$
by subtracting the logarithmic derivatives of $r_2-r_3$ and $r_1-r_3$.
Thus $\sum_i r_i\Phi_{v_i}=-(r_1+r_2+r_3)\Phi_W$.
Taylor expansion using \eqref{eq:block} and \eqref{eq:mark} now yields
\[
\Phi_W\mathbb E w+
             \tfrac12\Phi_{WW}\mathbb E(w^2-6\Delta)=O(u^3).
\]
Here each mixed term involving a remote displacement and $w$ is
$O(u^3)$, since the remote displacements are $O(u^2)$ and the
configuration remains separated. At the two ideal triples
$r_1+r_2+r_3$ equals $0$ and $1-1/\sqrt3$, respectively. Thus the two
linear equations have a uniformly bounded inverse. This proves the
first estimate. The second follows from
$w^2+\Delta\ge u^2$ and \eqref{eq:block}. Summing the conditional
lower bound on $\Delta$ and using total loss at most $t_*+2u^2$
proves the block count.
\end{proof}

\subsection{Time near the reflecting endpoint}
Write $x_j,t_j$ for the black angle and elapsed log loss at the start
of block $j$. When $x_j$ is near zero, the cotangent in
\eqref{eq:arc} can be large. The next estimate controls the accumulated
error in this region.

\begin{lemma}\label{lem:occupation}
Summing over the blocks actually started, one has
\begin{equation}\label{eq:occ}
\mathbb E\sum_j \frac{u^2}{x_j\vee u}\le C(1+t_*).
\end{equation}
\end{lemma}
\begin{proof}
Choose a bounded nondecreasing function $\psi$ on $[0,2\pi]$ with
$\psi(0)=0$ and
\[
\psi'(x)=\min\{x/(2K u),1\}\chi(x),
\]
where $\chi$ is a smooth nonnegative cutoff equal to one up to some
$c<x_0/4$ and zero from $2c$ onwards. For $x\le Ku$,
Lemma~\ref{lem:block} gives $\Delta x\ge w$.
By \eqref{eq:mom}, $\E|w|\ge \E(w^2)/(2u)\gtrsim u$ and
$\E w=O(u^3)$, whence $\E[(w_+)^2]\gtrsim u^2$.
The supporting line at $x$ gives
$\psi(x+\Delta x)-\psi(x)\ge\psi'(x)\Delta x\ge\psi'(x)w$
even if $x+w<0$. For positive $w$ we can add the quadratic term since
$x+w\le 2Ku$. Thus the conditional expected increase is at least
\[
\psi'(x)\mathbb E w+
                    \mathbb E[(w_+)^2]/(4K u)\ \gtrsim\ u .
\]
For $K u<x\le c/2$, use convexity, $\psi'\ge1/2$, \eqref{eq:arc}, \eqref{eq:mom} and
$\cot(x/2)\gtrsim 1/x$. The expected increase is at least $c' u^2/x$, taking $K$ large
so that the error $C u\Delta/x^2$ is absorbed. Elsewhere it is at least $-C u^2$ by
\eqref{eq:arc}, \eqref{eq:mom} and a bounded second derivative away from zero (and the
function is constant well before $2\pi$). We sum these inequalities,
using boundedness of $\psi$ for the telescoping term and the expected
block count in Proposition~\ref{pr:mom} for the $O(u^2)$ terms.
This proves \eqref{eq:occ}.
\end{proof}

\section{A transform estimate on a vertical line}\label{sec:transform}
We want the probability that the terminal component has a radius
much smaller than $R$ but still large on the lattice scale. A
bound for the Laplace transform along an entire vertical line lets
us isolate such radii by Fourier inversion. We set $e^{-s\infty}=0$
for $\Re s>0$.

\begin{proposition}[Transform of the terminal radius]\label{pr:transform}
For some absolute $c>0$, uniformly over the initial domains,
\begin{equation}\label{eq:transform}
\left|\mathbb E e^{-s T}-\frac{1}{2\cos(\pi\sqrt{1/9-4s/3})}\right|
             \le C (1+|s|)^4 R^{-c},\qquad \Re s=1 .
\end{equation}
\end{proposition}

\subsection{The comparison function}
The variance per unit time in \eqref{eq:mom} is six to first order,
while \eqref{eq:arc} gives a drift of $\cot(x/2)$ for the angular
length. This explains the differential operator below. Its continuum
counterpart occurs in the radial computations of \cite{LSW,SSW}.

\begin{lemma}\label{lem:ode}
For $\Re s=1$ the equation
\begin{equation}\label{eq:ode}
3f''+\cot(x/2)f'=sf,\qquad f'(0)=0,\qquad f(2\pi)=1
\end{equation}
has a solution $f_s$ with $|f_s|\le 1$ and
\begin{equation}\label{eq:cos}
f_s(0)=\frac{1}{2\cos(\pi\sqrt{1/9-4s/3})}.
\end{equation}
For $M=1+|s|$ this solution satisfies
\begin{equation}\label{eq:ders}
\begin{array}{ll}
 |f'|\le C M x,\quad |f''|\le C M,\quad |f'''|\le C M^2/x
             & (0<x\le 1),\\
 |f'|\le C M(2\pi-x)^{-2/3} & (1\le x<2\pi),\\
 |f^{(i)}|\le C M^2(1+(2\pi-x)^{-3}),\quad i=2,3
             & (1\le x<2\pi),\\
 |1-f(2\pi-v)|\le C M v^{1/3} & (0\le v\le1).
 \end{array}
\end{equation}
\end{lemma}
\begin{proof}
With $z=\sin^2(x/4)$ take
\[
f_s(x)=\frac{{}_2 F_1(A,B;5/6;z)}
                         {{}_2 F_1(A,B;5/6;1)},\qquad
     A,B=1/3\pm\sqrt{1/9-4s/3}.
\]
Substitution gives \eqref{eq:ode}. The exponent difference at $1$
is $1/6$, and the even expansion at zero gives the Neumann condition.
Writing $\nu=\sqrt{1/9-4s/3}$, Gauss summation gives
\[
 {}_2F_1(A,B;5/6;1)
 =\frac{\Gamma(5/6)\Gamma(1/6)}
 {\Gamma(1/2-\nu)\Gamma(1/2+\nu)}
 =2\cos(\pi\nu)
\]
by reflection. This proves \eqref{eq:cos}, with a nonzero denominator
on the chosen line.

For $p_0(x)=\sin^{2/3}(x/2)$ the equation is
$(p_0 f')'=s p_0 f/3$. Consequently
\[
 (p_0(|f|^2)')'=2p_0\bigl(|f'|^2+|f|^2/3\bigr)\ge0 .
\]
The flux at zero vanishes. Hence $|f|$ increases to one. Integrating
the equation from zero bounds $|f'|$ by $CMx$ near zero and
$CM(2\pi-x)^{-2/3}$ near the other endpoint. The latter bound integrates
to the final estimate in \eqref{eq:ders}. Substitution back into the
equation and its derivative yields the second and third derivative
bounds.
\end{proof}

\subsection{Accumulation of the local errors}
We compare the discounted function $e^{-st}f_s(x)$ at the two ends of a block.
\begin{lemma}\label{lem:drift}
The conditional drift of $e^{-s t_j}f_s(x_j)$ over a block has absolute value bounded by
\begin{equation}\label{eq:drift}
C M^4\left(\frac{u^3}{x_j\vee u}+u^3\epsilon^{-4}\right).
\end{equation}
\end{lemma}
\begin{proof}
For $x\le K u$ this follows from $x_{\rm end}=O(u)$, \eqref{eq:ders} and
$\Delta=O(u^2)$. For $x>K u$, set $d=\min(x,2\pi-x)$ as in \eqref{eq:arc}. The changes
along the Taylor segment have distance at least $d/2$ from the endpoints, for $K$
large. By \eqref{eq:arc} and \eqref{eq:mom},
\[
\begin{aligned}
  \mathbb E\Delta x&=\cot(x/2)\mathbb E\Delta+O(u^3+u^3/d^2),\\
  \mathbb E(\Delta x)^2&=6\mathbb E\Delta+O(u^3+u^3/d).
 \end{aligned}
\]
The main terms cancel against $-s f\,\mathbb E\Delta$ by \eqref{eq:ode}. Near zero the
first error is multiplied by $O(M x)$, the second by $O(M)$, and the third-order
spatial remainder is $O(M^2u^3/x)$. Near $2\pi$, the first derivative bound in
\eqref{eq:ders} and the equation \eqref{eq:ode} give
$|f''|\lesssim M(1+(2\pi-x)^{-5/3})$. With $2\pi-x\ge\epsilon$
at the start, the first two errors thus cost at most
$CMu^3\epsilon^{-8/3}$ together, and the cubic remainder costs
$CM^2u^3\epsilon^{-3}$. The discount contributes a second-order
error $O(M^2 u^4)$ and a cross term bounded by $C M u^3\sup|f'|$ on the segment. This
gives \eqref{eq:drift}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pr:transform}]
Telescoping \eqref{eq:drift} from the all-white state $x=0$ costs at
most
\[
 CM^4(1+t_*)u\epsilon^{-4}
\]
by Lemma~\ref{lem:occupation} and Proposition~\ref{pr:mom}.
At a stopping boundary with $t\ge t_*$, both the discounted function
and the final discount have modulus at most $R^{-1/2}$.

Otherwise the white interval has length at most $\epsilon$. In the
disk coordinates at this stopping state, every subsequent white
revelation is connected by previously uninspected white tiles to this
interval. Every black revelation touches the interval or one of these
white tiles. This follows by tracing the white edges used in the
exploration rule in Lemma~\ref{lem:peel}. Lemma~\ref{lem:ann} bounds the conditional probability
of a white path from distance at most $2\epsilon$ from the tip to
distance $\sqrt\epsilon$ by $O(\epsilon^{c_1})$ for some $c_1>0$.
Here $t<t_*$, so $m=Re^{-t}>R^{1/2}$ and
$m^{-1/10}\le R^{-1/20}\le 2\epsilon$ since $\epsilon=R^{-p/10}$
and $p<1/24$.

Except on that event, Lemma~\ref{lem:tile} puts every subsequently
revealed tile within $2\sqrt\epsilon$ of the tip in this chart. The
disk of radius $1-3\sqrt\epsilon$ about zero is connected and avoids
all those tiles, so it remains in the retained component even if other
components are discarded. Monotonicity of conformal radius bounds the
remaining loss by $C\sqrt\epsilon$. Using \eqref{eq:ders} and
$|1-e^{-sv}|\le Mv$ for $v\ge0$, the final comparison costs at most
$C(M\epsilon^{1/3}+M\sqrt\epsilon+\epsilon^{c_1})$.
Since $u\epsilon^{-4}=u^{3/5}$, the sum of all errors is bounded
by $CM^4R^{-c}$ for some $c>0$. Equation~\eqref{eq:cos} gives the
initial value.
\end{proof}

\section{From the terminal radius to the site event}\label{sec:couple}
We first test whether the unexplored component has radius comparable
to a chosen length $\ell$ between one and $R$. This test sees the
pole of the transform. Its normalization depends on the test function.
Comparing two domains with the same $\ell$ will eliminate that
normalization.

\subsection{Inverting the transform}
Let $h$ be a nonnegative smooth function supported on $[-1,1]$,
not identically zero, and let $H(s)=\int_{\R}e^{sv}h(v)\,dv$. For
$\ell=R^{1-\gamma}$ put
\[
 Z_\ell(U)=h\left(\log\frac{\ell}{\crad_0 U_*}\right)
 =h(T-\log(R/\ell)),
\]
with value zero when $U_*=\varnothing$.

\begin{lemma}[Smoothed arm weight]\label{lem:smooth}
For $0<\gamma<\min(1,c/(1+a))$, where $c$ is from
Proposition~\ref{pr:transform}, there exists $\eta_1>0$ such that
\begin{equation}\label{eq:smooth}
\mathbb E Z_\ell(U)= k(\ell/R)^a(1+O(R^{-\eta_1})),
            \qquad k=\frac{3H(-a)}{8\pi}>0.
\end{equation}
The estimate is uniform over $U$ for fixed $h,\gamma$. It holds
uniformly also for every $U'$ of radius
$R'\in[R/3,3R]$ with $R'$ on the right and the original $\ell$.
\end{lemma}
\begin{proof}
Fourier inversion on the line $\Re s=1$ and \eqref{eq:transform} give
\[
\mathbb E Z_\ell(U)=\frac{1}{2\pi i}
   \int_{\Re s=1}
       \frac{H(s)(R/\ell)^s}{2\cos(\pi\sqrt{1/9-4s/3})}\,ds
                         + O((R/\ell)R^{-c}).
\]
Repeated integration by parts gives rapid vertical decay of $H$ on
fixed strips. In particular the fourth power in the transform error
is integrable against $|H|$. The cosine is even in the square root,
so the integrand is meromorphic without a branch cut. Its reciprocal
cosine factor is bounded at large imaginary parts in the strip
$-1\le\Re s\le1$. On moving to $\Re s=-1$ we cross only the pole
where $1/9-4s/3=1/4$, namely $s=-5/48$. The derivative of the
denominator there is $8\pi/3$. The residue gives the displayed main
term. The integral on the new line is $O(\ell/R)$. Dividing the two
errors by $(\ell/R)^a$ gives
$O(R^{-\gamma(1-a)}+R^{(1+a)\gamma-c})$. The same bounds hold
up to constants when $R$ is replaced by $R'$ in the inversion.
\end{proof}

\subsection{Conditioning outside a common ball}
Fix $U,U'$ as above. Write $B_j$ for the graph ball of radius $j$
about zero, and call its sphere of radius $j$ layer $j$. By Koebe's theorem both domains contain $B_{c_2R}$ for a
small absolute $c_2>0$. We suppress integer parts of radii. Let $\pi(j)$
be the white arm probability from zero to layer $j$ and $\pi(i,j)$ the
probability of a white arm between layers $i$ and $j$ in their annulus.
We use quasi-multiplicativity \cite[Proposition 16]{Nolin}. For a one-arm event the gluing estimate follows by
requiring circuits and crossings in a bounded number of intermediate
annuli. In particular, with $L=\lceil100\ell\rceil$,
\begin{equation}\label{eq:qm}
\pi(j)=j^{-a+o(1)},\qquad
     \pi(L,c_2 R)\asymp \frac{\pi(c_2 R)}{\pi(L)}
                    =(L/R)^{a+o(1)}.
\end{equation}
Here we use the exponent theorem of \cite{LSW} and
$\log(R/L)\sim\gamma\log R$ with fixed $\gamma>0$.

In $U$ let $A_U=\{Q\cap B_L\ne\varnothing\}$ and use the analogous
event $A_{U'}$ in $U'$. Stopping at first entry shows that $A_U$ is
measurable on layers of index at least $L$. It is necessary for the
arm from zero. It is also necessary for $Z_\ell(U)\ne0$, since then
$\crad_0 U_*\le e\ell$. The distance to the boundary is at most
the conformal radius. Across a nearest boundary edge one finds a
tile of $Q$ or a neighbor of such a tile. The fixed factor in $L$
absorbs both the tile size and the graph-to-Euclidean comparison.

\begin{lemma}[A common interior]\label{lem:couple}
There is a coupling of the laws conditioned on $A_U$ and $A_{U'}$
with the following property. Except on an event of probability at
most $C(L/R)^b$, a white circuit surrounding $B_{2L}$ is connected
to the exterior in both domains and the two colorings agree inside
it. The constants $C,b>0$ are absolute. On failure, conditional on
the entire record of the coupling up to that decision, each coloring
in $B_{L-1}$ still has its original product law.
\end{lemma}
\begin{proof}
We use the outside-in coupling of \cite{Kesten} and
\cite[Proposition 5.2]{GPS}. A white circuit reached from the exterior
serves as a new boundary. Once two such boundaries agree, the same
random colors can be used inside them. We describe what information
is revealed in looking for this agreement, since even on failure we
will need to estimate the cost of an arm near zero.

\emph{Where to look.}
Write $[i,j]$ for the union of layers $i$ through $j$. Fix a large
integer $M$. One stage uses two annuli at scale $j$,
\[
  [16j,Mj-1]\quad\text{for the search},\qquad
  [j,2j]\quad\text{for the trial}.
\]
Write $d=Mj$. We take scales decreasing by a factor $2M$, with
$d\le c_2R$ and $j\ge 4L$. This gives
$m_0\asymp\log(R/L)$ stages for large $R/L$. All circuits below
are simple polygons of white sites surrounding zero. By RSW we
can fix $M$ so that a search annulus contains no such circuit with
probability at most $1/8$ under the product law, by using disjoint
fixed-ratio subannuli.

\emph{What a search reveals.}
We look for the outermost circuit $\Gamma$ in the search annulus.
This can be done without inspecting its strict interior. Indeed the
exterior boundary of the union enclosed by two intersecting circuits
can be traced along their white edges. Removing excursions gives
a surrounding circuit enclosing both. Thus a proposed white circuit
is outermost precisely when no larger circuit can be traced on it
and to its exterior. This test uses no interior sites. Absence of a circuit can be decided
in the search annulus alone.

On success reveal the exterior of $\Gamma$ as well. A path witnessing
$A_U$ must hit $\Gamma$, so the record already contains a connection
from the exterior of $U$ to $\Gamma$. Given this record the only
remaining requirement of $A_U$ is an arm from $\Gamma$ to layer $L$
inside $\Gamma$. Indeed the two paths can be joined along $\Gamma$.
Consequently the law on the strict interior is product measure
conditioned on this one arm, with $\Gamma$ fixed white. Denote it by
$\mu_\Gamma$. The same description holds in $U'$.

\emph{A trial that works for either boundary.}
Given $\Gamma$, record the outermost circuit in $[j,2j]$, with a
null outcome if there is none. For each possible circuit $\sigma$
let $E_\sigma$ be the event that it is this outermost circuit.
For some absolute $c_4>0$ we claim that
\[
  \mu_\Gamma(E_\sigma)\ \ge\ c_4\,\lambda_j(\sigma),\qquad
  \lambda_j(\sigma)=
  \frac{\PP(E_\sigma,\ L\leftrightarrow d)}{\pi(L,d)} ,
\]
where the right side uses ordinary product percolation and the
connection is in $[L,d]$. In fact, the conditioning event for
$\mu_\Gamma$ requires reaching layer $16j-1$ before touching
$\Gamma$. Its probability is at most
$\pi(L,16j-1)\le C\pi(L,d)$ by quasi-multiplicativity and the fixed
ratio of the two outer radii. For the numerator, sample an unrestricted
configuration and keep only the sites strictly inside $\Gamma$,
setting $\Gamma$ white. The event $E_\sigma$ is unchanged. Any arm
to $d$ gives an arm to $\Gamma$ by stopping at first contact.
This proves the claim.

The total mass of $\lambda_j$ is the probability of a trial circuit
conditional on $L\leftrightarrow d$. Harris's inequality and RSW
bound it below by a positive constant. When both searches succeed
we can thus give the two trial outcomes a common value with
probability at least $c_3>0$ uniformly in the two search circuits. Explicitly, with probability equal to the mass of
$c_4\lambda_j$ we draw one circuit from its normalization. Otherwise
we draw from the two normalized remainders. On agreement at a circuit
$\sigma$, the same exterior argument gives the law $\mu_\sigma$
inside it in both domains. We draw this interior just once.

\emph{What survives a failed trial.}
It is important that the common draw concerns only the circuit.
Given the two trial outcomes, all remaining sites in each domain
can still be sampled from that domain's conditional law given its
own observations. On a missed trial or search, we do this only as
far as layer $j$, completing the two exterior records separately.
The full record now consists of the colors on layers of index at
least $j$ in each domain, the search and trial outcomes, and the
auxiliary random choices used to couple those outcomes.
Each outcome is a function of its own exterior colors. Given those
colors, the probabilities of the auxiliary choices depend only on
these outcomes and the preceding exterior records. They give no
further information about the interiors. Thus at the next search
the same conditional law argument applies, by induction. In particular
if all stages fail, $A_U$ and $A_{U'}$ themselves use only layers
of index at least $L$. In each marginal the product law on $B_{L-1}$
is unchanged even given the failure record.

\emph{Counting opportunities.}
Consider all search annuli in either completed marginal, even those
that would follow an early agreement. Under product measure their
failures are independent, so the probability of more than $m_0/4$
failures is exponentially small in $m_0$. This event is decreasing,
whereas $A_U$ is increasing. Harris's inequality therefore preserves
the upper bound under conditioning, and likewise for $A_{U'}$.
Apart from these two exceptional events, failure requires at least
$\lfloor m_0/2\rfloor$ unsuccessful paired trials. At each paired
trial, conditional on the record just before the draw, the chance
of missing is at most $1-c_3$. Iterating at the successive trial
times bounds the probability of reaching and missing that many
trials by $(1-c_3)^{\lfloor m_0/2\rfloor}$. Both bounds are powers
of $L/R$, as required.
\end{proof}

\begin{proposition}[Comparison of domains]\label{pr:ratio}
There is an absolute $\eta_2>0$ such that, uniformly over all pairs
$U,U'$ with $R/3\le R'\le3R$ as $R\to\infty$,
\begin{equation}\label{eq:ratio}
\frac{\pi_U}{\pi_{U'}}=
             (R'/R)^a(1+O(R^{-\eta_2})).
\end{equation}
\end{proposition}
\begin{proof}
On agreement in Lemma~\ref{lem:couple}, the white cluster attached
to the exterior agrees inside the common circuit, since there it is
determined by connections to the circuit. Deleting the circuit and
its neighbors confines $U_*$ to the inside. Hence both the site event
and the smoothed weight agree. This gives
\begin{equation}\label{eq:cond}
\begin{aligned}
 |\,\pi_U/\mathbb P(A_U)-\pi_{U'}/\mathbb P(A_{U'})\,|
                         &\le C\pi(L)(L/R)^b,\\
 |\,\mathbb E[Z_\ell(U)\mid A_U]-\mathbb E[Z_\ell(U')\mid A_{U'}]\,|
                         &\le C(L/R)^b .
 \end{aligned}
\end{equation}
The factor $\pi(L)$ in the first line is essential. Even upon failure,
the arm still has to reach layer $L-1$ from zero through independent,
unexamined sites. This costs $\pi(L-1)\asymp\pi(L)$.
Conversely, given $A_U$, a white circuit between layers $1.2L$ and
$1.5L$ and a white arm from zero to $2L$ suffice for the site event.
RSW and positive association therefore give
$\pi_U/\PP(A_U)\gtrsim\pi(L)$.

For the other line, $Z_\ell$ is bounded and vanishes off $A_U$.
Lemma~\ref{lem:smooth}, \eqref{eq:qm} and
$\PP(A_U)\le\pi(L,c_2R)$ give
\[
 \E[Z_\ell(U)\mid A_U]\gtrsim
 \frac{(\ell/R)^a}{\pi(L,c_2R)}\gtrsim (L/R)^{b/2}
\]
for large $R$, since the residual exponent tends to zero. These
lower bounds hold also in $U'$. Both errors in \eqref{eq:cond}
are therefore small in relative terms. Taking the ratio of the two
conditional quantities cancels the probabilities of $A_U$ and $A_{U'}$.
In particular
\[
 \frac{\pi_U}{\pi_{U'}}
 =\frac{\E Z_\ell(U)}{\E Z_\ell(U')}
     \bigl(1+O((L/R)^{b/2})\bigr).
\]
The common $\ell$ permits a second cancellation, this time of
$k\ell^a$ in Lemma~\ref{lem:smooth}. Since $L/R\asymp R^{-\gamma}$
this proves \eqref{eq:ratio}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:arm}]
Let $U_k$ be the tile domains for graph balls of radii $2^k$ and
$R_k=\crad_0 U_k=c_H2^k+O(1)$. By Proposition~\ref{pr:ratio},
\[
 \left|\log(R_{k+1}^a\pi_{U_{k+1}})-\log(R_k^a\pi_{U_k})\right|
 \lesssim 2^{-k\eta_2}.
\]
The series is summable. Thus the logarithms tend to a finite real
number $\log c_*$ with error $O(2^{-k\eta_2})$, giving $c_*>0$.
Every large $R$ lies within a factor three of some $R_k$. One more
application of Proposition~\ref{pr:ratio} gives the claimed uniform law.
\end{proof}

\section{Recovering the diameter from directional widths}\label{sec:diam}

A radius event tests whether the cluster leaves one domain. A
diameter event involves two sites, neither of which need be the origin.
We approximate the diameter by a maximum of widths. The joint
distribution of all the required support values can then be read from
exit probabilities for polygons.

For even $n\ge4$ let $v_1,\dots,v_n$ be equally spaced unit vectors,
indexed cyclically. The cluster $K$ is finite almost surely by
Corollary~\ref{cor:radius}, and $X_i=\max_{z\in K}v_i\cdot z$ is
nonnegative. Projecting a diameter onto the nearest direction gives
\begin{equation}\label{eq:width}
 \cos(\pi/n)D_K\le \max_i(X_i+X_{i+n/2})\le D_K.
\end{equation}
For $t=(t_1,\ldots,t_n)$ with positive coordinates put
\[
 P(t)=\{z:v_i\cdot z<t_i,\ 1\le i\le n\},\qquad
 g(t)=\crad_0(P(t))^{-a}.
\]

\begin{lemma}[Polygon tests]\label{lem:poly}
For integers $J\ge2$ and $1/J\le t_i\le1$, uniformly in $n,J,t$
when $r/J$ is sufficiently large, one has
\begin{equation}\label{eq:polygon}
 r^a\PP(\exists i:X_i>rt_i)=c_*g(t)+O(J^{a+\eta}r^{-\eta}),
\end{equation}
where we take the exponent in Theorem~\ref{th:arm} at most one.
\end{lemma}
\begin{proof}
Among the lattice centers satisfying $v_i\cdot z\le rt_i$ for all $i$,
retain the component of zero and take the domain formed by its tiles.
There are no holes. Every violating center can move to infinity by
increasing a violated projection. Any other discarded component touches
a violating center. Construct a second domain with the thresholds
$rt_i+2$. The event in \eqref{eq:polygon} requires an arm to the inner
boundary of the first domain. It follows from an arm to the inner
boundary of the second, since a boundary site there has a neighbor
violating an enlarged constraint and thus itself violates an original
constraint.

Both domains contain $(1-C_0J/r)rP(t)$ and are contained in
$(1+C_0J/r)rP(t)$ for an absolute $C_0$, say $C_0=5$. Indeed the
change in each supporting level is $C_0Jt_i\ge C_0$ regardless of $n$.
For the inner inclusion, all tiles meeting the segment from zero to any point of the contracted
polygon have centers satisfying all constraints by the fixed margin.
They form an edge-connected set, since even two tiles meeting at
a vertex share an edge. In particular every tile containing the
endpoint lies in the retained component. For the outer inclusion, a
point of any retained tile differs in projection from its center by
at most one, even for the thresholds enlarged by two. The two conformal radii are therefore
$r\crad_0(P(t))(1+O(J/r))$ by monotonicity. Since
$\crad_0(P(t))\ge1/J$ and $J/r\le(J/r)^\eta$, Theorem~\ref{th:arm}
gives the claimed uniform error.
\end{proof}

\subsection{A finite approximation to the constant}
Partition $[0,1]$ into $[0,1/J]$ and $((j-1)/J,j/J]$ for $2\le j\le J$.
A cell of the product partition is successful if the largest sum of
opposite coordinates of its lower corner exceeds one. Let $B_r$ be the
event that some $X_i/r>1$ or that $(X_i/r)_i$ belongs to a successful
cell. Each coordinate loses at most $1/J$ in rounding, so
\begin{equation}\label{eq:sandwich}
 \{D_K>br\}\subseteq B_r\subseteq\{D_K>r\},\qquad
 b=\frac{1+2/J}{\cos(\pi/n)} .
\end{equation}

For a cell $C$ let $\Delta_C$ mean the product over coordinates of
evaluation at the upper endpoint minus evaluation at the lower endpoint,
omitting the subtraction when the lower endpoint is zero. Define
\[
 k_{n,J}=c_*\left(g(1,\ldots,1)-
                 \sum_{C\ \mathrm{successful}}\Delta_Cg\right).
\]
Every successful cell has a positive lower endpoint in at least one
coordinate. Hence $\Delta_C$ kills the constant term of the joint
distribution function. Applying Lemma~\ref{lem:poly} at the at most
$2^n$ corners needed per cell gives
\begin{equation}\label{eq:grid}
 r^a\PP(B_r)=k_{n,J}+O\bigl((2J)^n J^{a+\eta}r^{-\eta}\bigr).
\end{equation}
No conformal radius at a vanishing threshold is needed.

\begin{proof}[Proof of Theorem~\ref{th:diam}]
Let $l,L$ be the lower and upper limits of $r^a\PP(D_K>r)$. They
are positive and finite by $D_K/2\le\max_{z\in K}|z|\le D_K$ and
Corollary~\ref{cor:radius}. For fixed $n,J$, \eqref{eq:sandwich}
and \eqref{eq:grid} give $b^{-a}L\le k_{n,J}\le l$.
Taking $J=n^2$ and sending $n$ to infinity gives
\[
 l=L=c_{\rm diam},\qquad
 k_{n,n^2}=c_{\rm diam}\bigl(1+O(n^{-2})\bigr).
\]
For the rate, choose an even $n\sim c\log r/\log\log r$ for fixed
$0<c<\eta/4$. The logarithm of $(2J)^nJ^{a+\eta}$ is
$(2c+o(1))\log r$, so both grid errors at $r$ and $r/b$ are
$O(r^{-\eta/2})$. The bounds
$\PP(B_r)\le\PP(D_K>r)\le\PP(B_{r/b})$ and $b=1+O(n^{-2})$ now
give the assertion. Color symmetry doubles the coefficient for the
cluster of the origin's own color, since the two alternatives are
disjoint.
\end{proof}

\appendix
\section{A crossing estimate uniform in the outer geometry}\label{sec:cardy}

Cardy \cite{Cardy} proposed the limiting formula for a crossing
probability, and Smirnov \cite{Smirnov} proved it for the triangular
lattice. For the rate, Mendelson, Nachmias and Watson
\cite[Theorem 1.1]{MNW} treat a fixed Jordan domain bounded by
analytic arcs meeting at positive angles. The main theorem of
Binder, Chayes and Lei \cite{BCL} allows general domains for site
percolation, with a domain-dependent exponent and threshold.
Binder and Richards \cite[Theorem 6.10]{BR} give a uniform exponent
for normalized marks, with a threshold depending in part on an
upper bound on the diameter.

In Proposition~\ref{pr:cardy} the conformal radius at zero may be
small compared with the diameter of the unexplored component.
Rescaling to make that radius one therefore leaves us with no fixed
diameter bound. We work instead in the disk chart. We first control
how much of the disk a tile can occupy and how likely an arm is to
escape a neighborhood of a boundary point. These two estimates let
us approximate the half-edge observable of Khristoforov and Smirnov
\cite{KS} by a holomorphic function with uniform error.

\subsection{How large is a tile in the disk?}
Here $U$ denotes the current domain $D$ of
Proposition~\ref{pr:cardy}. Write $\psi:\D\to U$ for its conformal
chart with $\psi(0)=0$, $m=|\psi'(0)|$, and $p=\psi^{-1}$. Both maps
extend continuously to the boundary. Koebe distortion gives
\begin{equation}\label{eq:koebe}
\dist(\psi(w),\partial U)\gtrsim m(1-|w|)^2,\qquad
  |\psi(w)-\psi(0)|\lesssim m(1-|w|)^{-2}.
\end{equation}

\begin{lemma}\label{lem:tile}
For every closed tile $P$ of $U$, $\diam p(P)\le C m^{-1/4}$.
Given a curve in $\overline U$, one can join tiles containing its
endpoints by an edge-adjacent chain of tiles of $U$ meeting the curve.
A walk along their half-edges between prescribed mid-edges of the
endpoint tiles stays within $Cm^{-1/4}$ of the curve in disk coordinates.
\end{lemma}
\begin{proof}
For any continuum $K$ in the open disk of diameter $b>0$,
\begin{equation}\label{eq:hit}
\mathbb P_0(\tau_K<\tau_{\partial\mathbb D})
                                        \gtrsim b.
\end{equation}
To see this, lift uniform measure on a diameter projection to a
probability $\sigma$ on $K$ with $\sigma(B(z,l))\le Cl/b$. One can
also take a weak limit of equally spaced lifts. Integrate the kernel
$G(z,w)/(1-|w|)$ against this measure, where
\[
G(z,w)=\tfrac12\log\big(1+
             (1-|z|^2)(1-|w|^2)/|z-w|^2\big).
\]
The potential is at least one at zero. Put $d=1-|z|$. For
$l=|z-w|<d/2$ the kernel is $O(d^{-1}\log(Cd/l))$. For $l\ge d/2$
it is $O(d/l^2)$. The near shells contribute at most
$C\sum_{k\ge1} k2^{-k}/b$ and the far shells at most
$C\sum_{k\ge0}2^{-k}/b$. The potential is continuous for compact
$K$ in the open disk, harmonic off $K$ and zero on the circle.
Stopping Brownian motion on hitting $K$ or the circle gives
\eqref{eq:hit}.

We apply this bound to a single tile. If its distance to the
boundary is greater than $\sqrt m$, the Schwarz lemma in a disk
centered at any $z$ of the tile gives
\[
 |p'(z)|\le \frac{1-|p(z)|^2}{\dist(z,\partial U)}\le m^{-1/2}.
\]
Integration along segments in the tile suffices. Otherwise choose a
point of $\partial U$ within $\sqrt m+O(1)$ of the tile. The connected
complement runs from this point to infinity, and the starting point
$\psi(0)$ is at least $m/4$ away by Koebe. To hit the tile, Brownian
motion must approach within $O(\sqrt m)$ of the chosen point before
hitting this complement. The Beurling estimate bounds its probability
by $C(\sqrt m/m)^{1/2}$. By conformal invariance and \eqref{eq:hit},
the disk image of every compact connected subset of the tile interior
has diameter at most $Cm^{-1/4}$. Exhausting the tile by contracted
copies and using continuity gives the same bound on the closed tile.

The tiles of $U$ meeting a curve form a finite connected union.
Their intersection graph is connected, and any two that meet at a
vertex also share an edge. A simple chain in this graph joins the
endpoint tiles. We can walk along each tile boundary to the midpoint
of the next shared edge. Every point visited belongs to a tile meeting
the curve, so the diameter estimate gives the asserted error. This
construction uses only tiles in the domain, even near a narrow slit.
\end{proof}

\subsection{A boundary crossing in disk coordinates}
In the plane we can block a long arm by a circuit of the other
color. Near the circle in the disk chart we need a path with both
ends on the boundary. The difficulty is that the two places where
we want to reach the boundary may look quite different in the
physical domain.
\medskip
\nopagebreak
\begin{lemma}[Blocking a boundary half-ring]\label{lem:ann}
For $m$ sufficiently large, $\zeta\in\partial\D$ and
$m^{-1/10}\le h\le1/100$, the layer
\[
h<|w-\zeta|<8h,\quad w\in\overline{\mathbb D},
\]
contains a black path joining its two banks on the circle with probability
at least an absolute constant. The path consists of tiles of $U$ and
separates the smaller and larger circular arcs in the layer.
For $m^{-1/10}\le \rho_1\le \rho_2\le1/100$, the probability of a monochromatic
connection from disk distance at most $\rho_1$ from $\zeta$ to at least
$\rho_2$ is
\begin{equation}\label{eq:ann}
O((\rho_1/\rho_2)^\xi)
\end{equation}
for some $\xi>0$, with either choice of color.
\end{lemma}

\begin{proof}
We will make two contacts with the boundary and join them through
the interior, as in Figure~\ref{fig:layer}. We choose a small absolute
$\kappa>0$ first, then take $m$ sufficiently large depending on
$\kappa$. Put
\[
b_\pm=\zeta e^{\pm3ih},\quad w_\pm=(1-\kappa h)b_\pm,\quad
    z_\pm=\psi(w_\pm),\qquad d_\pm=\dist(z_\pm,\partial U).
\]
Both $d_\pm$ tend uniformly to infinity by \eqref{eq:koebe}. We first anchor at one of
these points, omitting the subscript. We claim with probability at least $c_{\rm hit}>0$ there
is a black circuit around $z$ within the annulus $[d/100,d/50]$ attached by black
tiles in $U$ to a boundary edge, all inside the disk neighborhood
\begin{equation}\label{eq:near}
|w-b|<h/4.
\end{equation}
\begin{figure}[bp]
\centering
\begin{tikzpicture}[x=7.6mm,y=7.6mm,font=\small]
 \begin{scope}
 \clip (-8.6,-8.5) rectangle (8.6,0.5);
 \clip (0,-100) circle (100);
 \fill[sea!6,even odd rule] (0,0) circle (8) (0,0) circle (1);
 \draw[gray,dashed] (0,0) circle (8) (0,0) circle (1);
 \draw[ochre,thick,densely dashed,-{Latex[length=2mm]}]
    (0,0)--(0,-6.8);
 \draw[sea,very thick] (-3,-.044) --(-3.05,-.36)
   ..controls (-3.15,-1.7) and (-1.6,-3.18).. (0,-3.18)
   ..controls (1.6,-3.18) and (3.15,-1.7).. (3.05,-.36) --(3,-.044);
 \foreach \i in {-1,1}{
    \draw[sea,thick,fill=white] (3.05*\i,-.36) circle (.15);
    \fill[sea] (3.05*\i,-.36) circle (.045);
 }
 \end{scope}
 \draw[black!80] (-8.55,-.366) arc[start angle=94.905,end angle=85.095,radius=100];
 \foreach \x/\lab in {-3/b_+,0/\zeta,3/b_-}{
  \fill (\x,-.005*\x*\x) circle (.057) node[above=3pt] {$\lab$};
 }
 \node[right] at (6,.38) {$\partial\D$};
 \node at (1.45,-1.05) {$h$};
 \node at (6.6,-5.22) {$8h$};
 \node[anchor=east,sea] at (-3.45,-.75) {$w_+$};
 \node[anchor=west,sea] at (3.45,-.75) {$w_-$};
 \node[text=sea,fill=sea!6,inner sep=2pt] at (0,-4) {connecting path};
 \node[right,ochre] at (0,-6) {outward arm};
\end{tikzpicture}
\caption{A boundary layer in the disk chart, in units of $h$. The two
contacts near $b_\pm$ are joined inside the layer. Any arm from the
inner arc to the outer arc must meet this path. The contact neighborhoods
are exaggerated for visibility.}
\label{fig:layer}
\end{figure}

\emph{Making contact.}
We first work in the full plane. Require black circuits about $z$ in
annuli of radii $[d/100,d/50]$ and $[3d,4d]$, and a path from inside
the first to outside the second, all within $B(z,6d)$. For the path one
can take a horizontal crossing of the rectangle of height $d/200$
centered at the height of $z$, extending from the vertical through $z$
to distance $5d$ to its right. For instance, require the circuit centers at radii between
$0.012d$ and $0.018d$, and between $3.2d$ and $3.8d$, respectively.
The first tile of the crossing is at distance at most $d/400+O(1)$
and the last at distance at least $5d-O(1)$ from $z$. Thus the
bounded errors in tracing a rectangle on the lattice are harmless. The crossing meets both circuits by planarity,
and RSW and positive association bound the probability below
independently of $\kappa$.

The outer circuit cannot consist entirely of tiles of $U$. Its polygon
of centers would lie in $U$, separating a nearest complementary point
at distance $d$ from infinity. We may therefore follow the connected
black graph from the inner circuit up to its first transition to an
exterior tile. Ending at the midpoint of the shared edge gives an
actual boundary contact. The path of centers and shared-edge midpoints
up to contact lies in $\overline U\cap B(z,7d)$.

\emph{Localizing the contact.}
By Koebe, $B(z,d/40)$ has disk image within $C\kappa h$ of $b$, for an absolute $C$.
We must still show that the contact occurs on the intended bank.
A short path in the physical plane alone need not stay close to $b$
in the chart. We find a crosscut that would force any path straying
too far to pass through a small deterministic target.

For $C'\kappa h<l<h/8$ use the crosscuts
\[
\Gamma_l=\psi(\{w\in\mathbb D: |w-b|=l\}),
\]
where $C'$ is a large fixed constant. They stay outside $B(z,d/10)$ by Koebe. Let
$a_l$ be the length of the portion inside $B(z,20d)$. Polar integration and
Cauchy–Schwarz give
\[
\int a_l^2\,dl/l\le 2\pi\,|B(z,20d)|.
\]
The interval of integration has logarithmic length
$\log(1/\kappa)-O(1)$. Choose $l$ deterministically with
$a_l\le C''d/\sqrt{\log(1/\kappa)}$. If $\Gamma_l$ meets
$B(z,8d)$, it must be entirely contained in $B(z,20d)$, since
otherwise the part between the two circles alone has length at
least $12d$. In this case the bound on $a_l$ controls the diameter
of the \emph{whole} crosscut, including its endpoints.

Suppose a tile in the chain up to contact leaves the neighborhood
\eqref{eq:near}. By Lemma~\ref{lem:tile} its center has disk
distance greater than $h/8$ from $b$ for large $m$, since
$m^{-1/4}=o(h)$. Following centers from the inner circuit to this
tile stays in $B(z,8d)$ and crosses $\Gamma_l$. If the crosscut
misses this ball such an escape is impossible. Otherwise choose one
point of the crosscut. The chain gives a black arm from within
$C''d/\sqrt{\log(1/\kappa)}+O(1)$ of that point to distance at
least $d/20$, since the crosscut avoids $B(z,d/10)$ and the inner
circuit lies in $B(z,d/50)$. The plane annulus bound of
Section~\ref{sec:peel} gives probability
$O((\log(1/\kappa))^{-\alpha/2})$. We can choose $\kappa$ so small
that this costs less than half the lower bound for making contact.
We have thus proved the claimed lower bound for a circuit attached
to a boundary edge in \eqref{eq:near}, using only tiles of $U$.

\emph{Joining the two contacts.}
In the disk, join $w_+$ to $w_-$ along the arc of the
circle centered at $\zeta$ through these two points that lies on
the inward side of their chord. This arc has length $O(h)$, lies in
$2h<|w-\zeta|<5h$ and stays at distance at least $\kappa h$ from
$\partial\D$. Indeed distance from the origin is maximal at its
endpoints. Divide it into steps of length at most $\theta\kappa h$.
Around the image of each division point $w$ take a square of half-side
$\lambda\kappa h|\psi'(w)|$. Choose $\lambda$ small and then
$\theta$ much smaller than $\lambda$. Koebe distortion places the
doubled squares in the layer, with the two end squares inside the
respective disks $B(z_\pm,d_\pm/200)$. The half-sides are bounded
below by a constant times $m(\kappa h)^2$ and hence tend uniformly
to infinity.

For consecutive squares the centers differ by less than a tenth
of the smaller half-side and the ratio of half-sides is at most
two, by the same distortion bound. Require a surrounding black
circuit between each square and its double. For each adjacent pair
also require a black crossing of a thin horizontal rectangle from
their common central region to beyond both doubled squares. For
example, in units of the smaller half-side start at the first
center, use height $1/4$ and extend six units to the right. We take
$\lambda$ small enough at the outset to keep these rectangles in
the layer as well. Each crossing meets both circuits. The resulting
path starts and ends inside the two anchor circuits, so it meets
both on the way. Only a bounded number (depending on $\kappa$) of
fixed-shape RSW events was used. They and the two localized contact
events are increasing in black. Harris's inequality gives a uniform
positive lower bound for their intersection. The joined path blocks
a white arm by planarity.

Taking layers separated by fixed factors, for instance $16$, gives
independent blocking events because their tile sets are disjoint.
There are at least $\log(\rho_2/\rho_1)/\log16-O(1)$ such trials. Their joint
failure has the bound \eqref{eq:ann}, after adjusting the constant
for nearby radii and bounded $m$.
\end{proof}

\subsection{Oscillation of the loop observable}
Let $a,b,c$ be boundary mid-edges whose disk images have separation
at least $\delta_0$. Here these letters denote marked points.
Split each edge at its midpoint and take the uniform distribution on
subsets of half-edges with odd vertices exactly $a,b,c,x$, where $x$
is another mid-edge. The degree bound three gives a pairing by paths.
All such configuration spaces have the same size, since symmetric
difference with a fixed path changes its two endpoint parities.
For $\tau=\exp(2\pi i/3)$ let $F(x)$ be the expectation of $\tau^j$
when $x$ is paired to the $j$th mark in the order $a,b,c$.
For boundary $x$ the value lies on the corresponding side of the
triangle with vertices $\tau,\tau^2,1$. Its affine coordinate along
that side is the crossing probability, with orientation as in
\cite[Definition 3 and equation (4)]{KS}.

\begin{lemma}[Continuity at two scales]\label{lem:cont}
For mid-edges $x,y$ distinct from the marks, after decreasing $\xi$
if necessary, the following bounds hold.
\begin{enumerate}
\item If $p(x),p(y)$ are within $h$ of the same point $\zeta$ on
the circle, $m^{-1/10}\le h\le1/100$, then
$|F(x)-F(y)|\lesssim_{\delta_0}h^\xi$.
\item If $x,y$ belong to a physical ball of radius $l\ge2$ centered at
distance $d\ge10l$ from the boundary, then
$|F(x)-F(y)|\lesssim(l/d)^\xi$.
\end{enumerate}
\end{lemma}
\begin{proof}
We detail the injection of \cite[Lemma 9]{KS} in the two geometries.
In the first case choose a fixed half-edge path $A$ from $x$ to $y$
in the disk neighborhood of radius $2h$, using Lemma~\ref{lem:tile}
to follow a segment. In the second case take the path within a physical
neighborhood of radius $O(l)$. It suffices to treat $h$ or $l/d$
small, since $|F|\le1$. Toggling membership of all edges of $A$
couples the two uniform laws. If the partner changes, both old pairing
paths must meet $A$, since an unaffected path would determine the
pairing. Denote two remote marks by $u_1,u_2$ and the third by $u_3$.
For the boundary estimate the remote marks can be taken at disk
distance at least $\delta_0/3$ from $\zeta$. In the interior case
any two suffice.

Here is why one can count the configurations where the partner
changes by means of a two-mark interface. Regard mid-edges as
vertices. Trace the old paths from $u_1,u_2$ up to their respective
first hits of $A$ and call the prefixes $P_1,P_2$. If the two marks
are paired to one another, these prefixes enter the same path from
opposite ends. Since that path meets $A$, the prefixes still have
no edge in common.

Delete the edges of $P_1\cup P_2$ from the underlying graph, keeping
their vertices. There is still a path from $x$ to $u_3$. Indeed
$A$ is intact, and the old path from $u_3$ to its first hit of $A$
uses neither deleted prefix. This includes the case $u_3\in A$.
Choose a simple such path by a fixed ordering, using only $A$ and
the two prefixes as data. Toggling along this chosen path removes
the odd vertices $x,u_3$ and leaves $u_1,u_2$ odd.

To invert the operation, start from each remaining odd mid-edge
and follow the unique interface until first hitting $A$. Every edge
of each prefix has been retained. At an internal vertex before
contact the two retained edges exhaust the possible even degree,
since the graph has maximum degree three. Thus the recovered paths
are exactly $P_1,P_2$. They determine the path to toggle back,
proving injectivity. The two configuration spaces have equal size,
so the probability of a change is bounded by the probability that
the two-mark interface visits $A$.

A uniform configuration with only $u_1,u_2$ odd is the interface
configuration for independent fair tile colors with the two exterior
arcs given opposite colors \cite[Section 1.2]{KS}. In the disk
neighborhood of radius $\min(\delta_0/10,1/100)$ about $\zeta$
the exterior color is constant. Along the other side of the interface
we see a connected path of actual tiles of the opposite color, from
near $A$ out of that neighborhood. Consecutive tiles coincide or
share an edge, by the three-face incidence at a vertex. In the
interior case either side supplies an arm to distance $d/2$.
Lemma~\ref{lem:ann} with fixed-factor buffers, or ordinary RSW in
the interior, bounds the probability of the image of the injection.
The change of the random variable has modulus at most two, giving
both estimates.
\end{proof}

\subsection{Approximation in the interior}
Choose $0<\xi<1$ common to Lemmas~\ref{lem:ann} and~\ref{lem:cont}.
Fix $0<\nu<\xi/20$ and set $\delta=m^{-\nu}$. Put $\Omega'=\psi((1-\delta/2)\D)$.

\begin{lemma}\label{lem:analytic}
There exists a holomorphic function $G_0$ on $\Omega'$ such that
for $z=\psi(w)$ with $|w|\le1-\delta$ and a mid-edge $e_z$ of a tile
containing $z$, one has $|G_0'(z)-F(e_z)|\lesssim m^{-c_4}$ for some
absolute $c_4>0$.
\end{lemma}
\begin{proof}
By \cite[Corollary 5]{KS} the discrete integral of $F$ around every
dual contour vanishes. Hence on the lattice of face centers there is a
complex primitive $G$ satisfying
\[
G(v)-G(u)=(v-u)F(e)
\]
for adjacent centers and the crossing mid-edge $e$. Extend $G$ affinely
on the elementary center triangles. This defines a continuous function
at distance greater than a fixed constant from the boundary. By
\eqref{eq:koebe}, $\Omega'$ lies at distance at least
$d_*=cm\delta^2$ from the boundary and in a ball of radius
$Cm\delta^{-2}$. On each triangle there, Lemma~\ref{lem:cont} gives
\[
|\overline\partial G|+|\partial G-F(e)|\lesssim d_*^{-\xi}
\]
for any of its three mid-edges. Indeed one can subtract the
complex-linear map of slope $F(e)$ and compare the edge increments.
The Cauchy transform then gives a holomorphic function
\[
G_0(z)=G(z)-\frac1\pi\int_{\Omega'}
                      \frac{\overline\partial G(v)}{z-v}\,d{\rm area}(v).
\]
The weak derivative of $G$ has no edge terms, by continuity. Integrating
the absolute kernel over a ball containing $\Omega'$ gives
$\|G-G_0\|_\infty\lesssim m\delta^{-2}d_*^{-\xi}$.

For $z=\psi(w)$ with $|w|\le1-\delta$, a disk about $z$ of radius $c' m\delta^2$ is
contained in $\Omega'$ by Koebe. On the circle of radius $h_*=m^{1-\xi/2}$ around $z$,
subtract the linear function of slope $F(e_z)$ for a neighboring mid-edge $e_z$. By
the local estimate in Lemma~\ref{lem:cont}, increments of $G$ minus this function
along the radii are bounded by $C h_*(h_*/d_*)^\xi$. Cauchy's derivative formula then
gives
\begin{equation}\label{eq:primitive}
|G_0'(z)-F(e_z)|\lesssim (h_*/d_*)^\xi+
                 m\delta^{-2}d_*^{-\xi}/h_* \le C m^{-c_4}.
\end{equation}
The two terms have orders $m^{(-\xi/2+2\nu)\xi}$ and
$m^{-\xi/2+(2+2\xi)\nu}$, respectively. Both exponents are negative
under our choice of $\nu$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pr:cardy}]
First let $a,b,c,d$ be the four marked boundary mid-edges in positive order.
Write $H(w)=G_0'(\psi((1-\delta)w))$, holomorphic on a neighborhood of the closed
disk, and let $f$ map the disk conformally to the equilateral triangle with vertices
$\tau,\tau^2,1$, taking $p(a),p(b),p(c)$ to their prescribed vertices. This
map is uniformly $1/3$-Hölder with constant depending only on the separation, by the
Schwarz–Christoffel formula. For $w$ on the circle, \eqref{eq:primitive} and the first
estimate of Lemma~\ref{lem:cont} show that $H(w)$ is within
$O_{\delta_0}(\delta^\xi+m^{-c_4})$ of the corresponding side segment. Indeed the
mid-edge at $(1-\delta)w$ can be compared with a boundary mid-edge of that arc of disk
distance $O(\delta)$ from $w$, by Lemma~\ref{lem:tile}. Choose it distinct from the
marks. At a vertex use either adjacent side, choosing a boundary point at disk
arclength $\delta/2$ into that side and then the mid-edge of an edge containing it.
Since tile disk diameters are $o(\delta)$ this is genuinely on the chosen side. At
points within $\delta$ of a vertex the comparison can likewise be made with both
sides, using a larger fixed multiple of $\delta$. Since the three side lines have
directions congruent modulo $\pi/3$, for some unit complex number $\lambda$,
\[
|\operatorname{Im}\{\lambda(H-f)^3\}|
                         \lesssim_{\delta_0} m^{-c_5}
\]
on the circle for an absolute $c_5>0$. Both functions there are bounded. By the
maximum principle the same holds inside. At distance at least $s$ from the circle the
derivative of $\lambda(H-f)^3$ is thus bounded by $C(\delta_0)m^{-c_5}/s$, by the
standard interior gradient estimate for the imaginary part and the
Cauchy--Riemann equations.

A derivative bound alone leaves an additive constant. We determine
it near the vertex common to two sides of the triangle.
Take $s=m^{-c_6}$ with $0<c_6<\min(c_5/2,\nu)$. At $(1-s)p(a)$ the estimate
\eqref{eq:primitive} and Lemma~\ref{lem:cont} put $H$ within
$O_{\delta_0}(s^\xi+m^{-c_4})$ of \emph{both} adjacent sides, so within that order of
their vertex. The function $f$ is also within $O_{\delta_0}(s^{1/3})$ of it. Integrating the derivative bound
over a segment of length at most two costs $O_{\delta_0}(m^{-c_5}/s)$.
This shows that $(H-f)^3$, and hence $H-f$, are uniformly small by a power of $m$ on
$|w|\le1-s$. At $(1-s)p(d)$ apply Lemma~\ref{lem:cont} and \eqref{eq:primitive} once
more to compare with the actual value $F(d)$. We obtain \eqref{eq:cardy} by \cite[equation (4)]{KS}.

For arc ends at vertices, bracket by boundary mid-edge arcs moved slightly in or out,
choosing the mid-edges so that attachment via a positive-length edge of the original
arc is bracketed. Each shift is boundedly many boundary edges, of disk length
$O(m^{-1/4})$ by Lemma~\ref{lem:tile}. The fixed separation gives enough intervening
edges for large $m$. Cardy's formula is smooth at separated disk points, so the
estimate follows with the same type of power bound.
\end{proof}

\section*{Declarations}
\declaration{Formal verification and availability}
The archive \cite{Archive} (revision \texttt{a2cbd60fc492}) contains
a separate proof of Theorems~\ref{th:arm} and~\ref{th:diam} and
Corollary~\ref{cor:radius}. The declaration
\href{https://github.com/aadrianvv/kiwi-math-slopdrop/blob/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/formalization/optional/r398/KiwiLean/R398/SharpOneArm.lean}{\texttt{KiwiLean.R398.sharpOneArm}}
uses Lean~4.35.0, Mathlib revision \texttt{56a005855ea1} and the
\href{https://github.com/TauCetiProject/TauCeti/tree/1f9b4414105d86e487a4ac4c3d3397076a44d0d2}{TauCeti library} (Apache~2.0)
for conformal mapping and boundary extension. The
\href{https://github.com/aadrianvv/kiwi-math-slopdrop/blob/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/formalization/optional/r398/README.md}{replay instructions}
identify the 528 modules of the development and the external sources.
The archived audit lists only \texttt{propext}, \texttt{Classical.choice}
and \texttt{Quot.sound} as axioms.

The formal proof establishes the crossing bound for both families
of marks used in Section~\ref{sec:blocks}. These are the only cases
required for the main results. The more general statement of
Proposition~\ref{pr:cardy} is proved here in Appendix~\ref{sec:cardy}
and remains outside the scope of that verification. Lemma~\ref{lem:step}
compares Brownian exits from two nested domains. The formal argument
controls the motion of the marks through the
\href{https://github.com/aadrianvv/kiwi-math-slopdrop/blob/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/formalization/KiwiLean/R398/PeelExchange.lean}{order of boundary points}
and the diameters of tiles in disk coordinates.
A replay on 2 January 2027 compiled 680 modules (528 project and
152 TauCeti) and checked the statement in \path{audit.lean}.
The correspondence with the written proof was assessed by reading.

To accommodate Hexagon's file-count limit, the project sources are stored
as JSON data in \path{anc/formalization/sources.json}. Running
\texttt{python3 anc/replay.py} from the extracted ZIP's root directory
automatically reconstructs the original source files, verifies their
SHA-256 checksums and replays the proofs.
The script downloads and checks the pinned TauCeti sources separately.

The file \path{anc/chronology.json} contains the earlier texts
and the GitHub record of the merge of 14~December 2026
(commit \texttt{3118f7bb25}).

\Needspace{18\baselineskip}
\provenance
This paper adapts the proof in my archive~\cite{Archive}, whose mathematical
texts are licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

I asked small swarms of AI agents to identify open problems in
mathematics and try to solve them. OpenAI's GPT-6.3 and GPT-6.2 Astra
agents did most of the work on the proofs, formalized the results in
Lean and drafted and revised the manuscript. I credit the agents with
all the key new ideas. Anthropic's Claude Fable 5.2
reviewed the arguments and the exposition.

I am an MSc student in mathematics and am not affiliated with any
research group. This topic is outside my area of expertise, and I do
not understand most of the arguments in this paper. Nevertheless, I
had independent agents check the arguments line by line and later
had them formalize the theorems in Lean, so I believe that what I present is correct.

Other models helped maintain the repository. \par\smallskip
An earlier draft of this paper appeared in version~4.0.0 of the archive on 31 December 2026 (\doiref{10.5281/zenodo.25844374}).

\funding
I received no external funding for this work and have no competing
interests to declare.\par


\begin{references}
\bibitem{BCL}
I. Binder, L. Chayes and H. K. Lei,
On the rate of convergence for critical crossing probabilities,
\emph{Ann. Inst. Henri Poincar\'e Probab. Stat.} \textbf{51}
(2015), 672--715. \doiref{10.1214/13-AIHP589}.

\bibitem{BR}
I. Binder and L. Richards,
Power rate of convergence of discrete curves: framework and applications,
\arxivref{2407.10243}, version 3 (2026).

\bibitem{Cam}
F. Camia,
On the density of 2D critical percolation gaskets and anchored clusters,
\emph{Lett. Math. Phys.} \textbf{114} (2024), article 45.
\doiref{10.1007/s11005-024-01793-0}. \arxivref{2312.11047}.

\bibitem{CN}
F. Camia and C. M. Newman,
Two-dimensional critical percolation: the full scaling limit,
\emph{Comm. Math. Phys.} \textbf{268} (2006), 1--38.
\doiref{10.1007/s00220-006-0086-1}. \arxivref{math/0605035}.

\bibitem{Cardy}
J. L. Cardy, Critical percolation in finite geometries,
\emph{J. Phys. A} \textbf{25} (1992), L201--L206.
\doiref{10.1088/0305-4470/25/4/009}.

\bibitem{CardyAnn}
J. Cardy, Crossing formulae for critical percolation in an annulus,
\emph{J. Phys. A} \textbf{35} (2002), L565--L572.
\doiref{10.1088/0305-4470/35/41/102}.

\bibitem{CardyON}
J. Cardy, The $O(n)$ model on the annulus,
\emph{J. Stat. Phys.} \textbf{125} (2006), 1--21.
\doiref{10.1007/s10955-006-9186-8}. \arxivref{math-ph/0604043}.

\bibitem{DGLZ}
H. Du, Y. Gao, X. Li and Z. Zhuang,
Sharp asymptotics for arm probabilities in critical planar percolation,
\emph{Comm. Math. Phys.} \textbf{405} (2024), article 182.
\doiref{10.1007/s00220-024-05028-0}. \arxivref{2205.15901}.

\bibitem{GPS}
C. Garban, G. Pete and O. Schramm,
Pivotal, cluster, and interface measures for critical planar percolation,
\emph{J. Amer. Math. Soc.} \textbf{26} (2013), 939--1024.
\doiref{10.1090/S0894-0347-2013-00772-9}. \arxivref{1008.1378}.

\bibitem{Kesten}
H. Kesten, The incipient infinite cluster in two-dimensional percolation,
\emph{Probab. Theory Related Fields} \textbf{73} (1986), 369--394.
\doiref{10.1007/BF00776239}.

\bibitem{KS}
M. Khristoforov and S. Smirnov, Percolation and $O(1)$ loop model,
\arxivref{2111.15612} (2021).

\bibitem{LSW}
G. F. Lawler, O. Schramm and W. Werner,
One-arm exponent for critical 2D percolation,
\emph{Electron. J. Probab.} \textbf{7} (2002), paper 2, 1--13.
\doiref{10.1214/EJP.v7-101}. \arxivref{math/0108211}.

\bibitem{LERW}
G. F. Lawler, O. Schramm and W. Werner,
Conformal invariance of planar loop-erased random walks and uniform
spanning trees, \emph{Ann. Probab.} \textbf{32} (2004), 939--995.
\doiref{10.1214/aop/1079021469}. \arxivref{math/0112234}.

\bibitem{MNW}
D. Mendelson, A. Nachmias and S. S. Watson,
Rate of convergence for Cardy's formula,
\emph{Comm. Math. Phys.} \textbf{329} (2014), 29--56.
\doiref{10.1007/s00220-014-2043-8}. \arxivref{1210.4201}.

\bibitem{Nolin}
P. Nolin, Near-critical percolation in two dimensions,
\emph{Electron. J. Probab.} \textbf{13} (2008), 1562--1623.
\doiref{10.1214/EJP.v13-565}. \arxivref{0711.4948v1}.

\bibitem{Sch}
O. Schramm,
Conformally invariant scaling limits: an overview and a collection of problems,
in \emph{Proceedings of the International Congress of Mathematicians,
Madrid 2006}, vol.~I, European Mathematical Society, 2007, 513--543.
\arxivref{math/0602151}.

\bibitem{SSW}
O. Schramm, S. Sheffield and D. B. Wilson,
Conformal radii for conformal loop ensembles,
\emph{Comm. Math. Phys.} \textbf{288} (2009), 43--53.
\doiref{10.1007/s00220-009-0731-6}.

\bibitem{Smirnov}
S. Smirnov, Critical percolation in the plane: conformal invariance,
Cardy's formula, scaling limits,
\emph{C. R. Acad. Sci. Paris S\'er. I Math.} \textbf{333}
(2001), 239--244. \doiref{10.1016/S0764-4442(01)01991-7}.

\bibitem{SW}
S. Smirnov and W. Werner,
Critical exponents for two-dimensional percolation,
\emph{Math. Res. Lett.} \textbf{8} (2001), 729--744.
\doiref{10.4310/MRL.2001.v8.n6.a4}. \arxivref{math/0109120}.

\bibitem{SXZ}
X. Sun, S. Xu and Z. Zhuang,
Annulus crossing formulae for critical planar percolation,
\arxivref{2410.04767}, version 2 (2025).

\bibitem{Dambock}
J.~Damböck, \href{https://github.com/JD-AI-Research-Labs/physics-commons-pc9120/tree/77e18d04166682db96a3eb7008296f8475d8b5ac}{Sharp lattice asymptotics for monochromatic arms}, proposed solution to Physics Commons PC-9120, 26 December 2026.

\bibitem{Shen}
Y.~Shen, \href{https://github.com/Brandon3555-ops/pc2245-planar-one-arm/tree/73a5a3f7cf3f260a3463ff00a4a345dfba1659b0}{Uniform two-sided planar one-arm bounds by discrete radial exploration}, proposed solution to Physics Commons PC-2245, 1 January 2027.

\bibitem{Archive}
A. V\'azquez Velasco, \emph{kiwi-math-slopdrop},
version 3.0.0 (2026), Zenodo, one-arm and diameter probabilities.
\doiref{10.5281/zenodo.25792506}.

\bibitem{Profile}
A. V\'azquez Velasco,
\emph{The two-sided cluster-size profile of near-critical triangular
percolation}, companion manuscript (2026),
\path{papers/pdf/percolation.pdf} in version~4.0.0 of the archive (\doiref{10.5281/zenodo.25844374}).
\end{references}
\end{document}